\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype,tikz}
\usepackage[a4paper,margin=26mm,headheight=14pt]{geometry}
\usepackage[colorlinks=true,linkcolor=deep,citecolor=deep,urlcolor=deep,pdfauthor={Eren Ercan}]{hyperref}
\definecolor{deep}{HTML}{143D52}
\definecolor{sea}{HTML}{087976}
\newtheorem{thm}{Theorem}

\newcommand{\Q}{\mathbb Q}

\newcommand{\PP}{\mathbb P}

\newcommand{\OO}{\mathcal O}

\newcommand{\Griff}{\operatorname{Griff}}

\newcommand{\Hom}{\operatorname{Hom}}

\allowdisplaybreaks[2]
\title[Smash powers of the modified diagonal]{Nonvanishing of the first $g-2$ smash powers of the modified diagonal and the Ceresa cycle}
\author{Eren Ercan}
\email{eren321@gmail.com}
\subjclass[2020]{Primary 14C25, 14H40; Secondary 14C30, 14H10}
\keywords{Modified diagonal, Ceresa cycle, Griffiths group, infinitesimal invariant, canonical pencil}
\date{27 December 2026}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Nonvanishing of the first g-2 smash powers of the modified diagonal and the Ceresa cycle}}
\begin{document}
\begin{abstract}
For a very general curve of genus $g\ge3$, every external power of the modified triple diagonal of order at most $g-2$ survives modulo algebraic equivalence. The same holds for the Ceresa cycle. In degree $r$ we detect a representation of the symmetric group on $3r$ letters of shape $(r+2,2^{r-1})$ in the Griffiths group. The genus bound $r+2$ is sharp for its component killed by all contractions. A canonical pencil identifies the deformation space used in the calculation with the quotient of the canonical series by the pencil. Its determinant survives the indeterminacy from algebraic equivalence. For each $g$ the construction also gives a cubic polynomial in divisor classes on a smooth rational fivefold whose first $g-2$ external powers survive modulo algebraic equivalence.
\end{abstract}
\maketitle
\tableofcontents
\medskip
\noindent{\small\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}p{.26\linewidth}p{.54\linewidth}r@{}}
\toprule
Hypotheses & Conclusion & Proof\\\midrule
Very general genus $g$ & Nonzero external powers of both cycles through $g-2$. & \hyperref[sec3]{\S\ref*{sec3}}\\
Traceless tensors & Sharp threshold $g=r+2$ for the indicated constituent. & \hyperref[sec4]{\S\ref*{sec4}}\\
One rational fivefold & A single divisor polynomial realizes the whole indicated range. & \hyperref[sec5]{\S\ref*{sec5}}\\
\bottomrule
\end{tabular}\par}
\medskip

\section{One curve}\label{sec1}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small]
\foreach \i in {0,1,2} {
\node at (0,-.70*\i) {$a$};
\node at (.7,-.70*\i) {$b$};
\draw[deep] (-.32,-.70*\i-.27) rectangle (1.02,-.70*\i+.27);}
\foreach \i/\j in {0/1,1/2,2/3}{
\node[sea] at (1.68,-.70*\i) {$\eta_{\j}$};
\draw[sea,very thick] (1.34,-.70*\i-.27) rectangle (2.04,-.70*\i+.27);}
\draw[<->,thick] (2.4,-.04)--(2.4,-1.37);
\node at (4.18,-.7) {alternate};
\draw[->,sea,thick] (5.3,-.7)--(6.6,-.7);
\node at (9,-.7) {$\det[\eta_i(\partial^{-1}u_j)]_{i,j=1}^3$};
\node[below] at (1,-1.83) {$P=\langle a,b\rangle$};
\node[below] at (9,-1.83) {$u_j\in W$};
\end{tikzpicture}
\caption{In genus five three triples share a pencil. Alternating the final letters gives a determinant. The same alternation makes every contraction of the test by a base form a boundary.}
\end{figure}

Use rational cycles on complex varieties and write $\Griff$ for homologically trivial cycles modulo algebraic equivalence. Let $C$ be smooth projective, $o\in C$, and put
\[
 z=\Delta_{123}-\Delta_{12}o_3-\Delta_{13}o_2-\Delta_{23}o_1+
             o_1o_2+o_2o_3+o_1o_3 .
\]
The omitted factors are units. This is the modified diagonal of Gross and Schoen. Write $J=J(C)$ and let $Z_1$ be the summand of the Abel curve on which $[m]_*$ acts by $m^3$.

\begin{thm}\label{nonzero}
On a very general curve of genus $g\ge3$, for $1\le r\le g-2$,
\[
        z^{\boxtimes r}\ne0\ \text{ in }\ \Griff^{2r}(C^{3r}),
  \qquad Z_1^{\boxtimes r}\ne0\ \text{ in }\ \Griff^{r(g-1)}(J^r).
\]
The orbit of the first class spans a space of dimension at least
\[
          f^{(r+2,2^{r-1})}
       =\frac{(3r)!}{(2r+1)(2r)(r!)^2(r-1)!}.
\]
The same nonvanishing holds for the external powers of the Ceresa difference $[C]-[-C]$ on $J$. All these representatives have zero ordinary Abel--Jacobi invariant if $r\ge2$.
\end{thm}

Here $f^\nu$ denotes the dimension of the Specht module of shape $\nu$. The independent-component calculation in \cite{E} concerns the larger dimension $(3r)!/(6^r r!)$ for $g\ge3r$. It also treats nonvanishing after addition on the Jacobian in that range. The argument here keeps separate factors on the Jacobian. It uses the infinitesimal invariant modulo algebraic equivalence of Voisin \cite{V} and the adjunction calculation for canonical forms in the study of the Ceresa invariant \cite{CP,PR}. The case $r=1$ is classical \cite{Cer,H}. For clarity, in genus three a nonhyperelliptic curve has a pencil of degree three by projection from the plane quartic. The theorem of Colombo and van Geemen \cite[Theorem 0.3]{V} removes the Beauville components of index at least two modulo algebraic equivalence. The Ceresa difference is therefore $2Z_1$ in that quotient and is nonzero for a very general curve by Ceresa's theorem. Under the addition map $C^3\to J$ with origin $o$, the pushforward of $z$ is $[3]_*[C]-3[2]_*[C]+3[C]$. Its component of index one is $6Z_1$. This proves both nonvanishings in genus three. The following argument treats the top power in every higher genus and then all lower powers.

\section{The first derivative}\label{sec2}

Work over an open of a fine moduli space with level structure, adjoining a section after a generically finite change if necessary. At a general point use
\[
  T=H^1(C,T_C),\quad A=H^0(C,K_C),\quad
  H^1(C,\OO_C)=A^*,\qquad \theta_u:A\longrightarrow A^*
\]
for the tangent space, the canonical series and its Kodaira--Spencer map in direction $u$. Take a base point free pencil $P=\langle a,b\rangle\subset A$ and put $E=A/P$, $m=g-2$. Set $W=\{u:\theta_u P=0\}$. The sequence
\[
 0\longrightarrow T_C\xrightarrow{(a,b)}
 \OO_C^2\xrightarrow{(-b,a)} K_C\longrightarrow0
\]
gives an isomorphism $\partial:E\to W$. Moreover
\[
           W\longrightarrow\Hom(E,E^*),\qquad u\longmapsto\theta_u
\]
is injective. Indeed the forms are symmetric, and infinitesimal Torelli holds at a nonhyperelliptic curve by Noether's theorem on multiplication of canonical forms.

Let $\eta\in E^*\subset A^*$ and put $\Omega(\eta)=a\wedge b\wedge\eta$ in $H^{2,1}(J)$. The first graded term of the class of the Abel curve after removal of the degree-zero Beauville component pairs on $u\in W$ with $\Omega(\eta)$ as
\[
                          \pm\eta(\partial^{-1}u).
\]
The sign is common to the choices of $u,\eta$. Here is the calculation. On the first-order deformation in direction $u$, lift $a,b$ to sections of the absolute cotangent bundle restricted to the curve. Such lifts exist since both connecting classes vanish. Their wedge, divided by the base differential, is a canonical form modulo $P$. In local splittings write the base components of the lifts as $f_i,g_i$. Their differences on overlaps are the contractions of the deformation cocycle with $a,b$, up to a common sign. Thus $a g_i-b f_i$ represents precisely $\pm\partial^{-1}u$ by the sequence. The lifts on the relative Jacobian restrict to such lifts under the Abel map, since the same cotangent obstruction on the Jacobian is $\theta_u$. Integrating their wedge against $\eta$ gives the asserted pairing by the projection formula. Terms from changing the lifts vanish since $\eta P=0$. This is the first-column calculation of \cite[Lemma 2.5]{V}. More explicitly the test has zero Higgs differential along $u$, so absolute lifts of the two holomorphic forms test the associated graded class. In the test against the full curve one can first project by multiplication on the Jacobian. The test with one base form has fibre degree three. Under pullback by $[l]$ each lifted holomorphic one-form can be taken in the $l$-eigenspace by removing its constant base component, and $\eta$ also has eigenvalue $l$. Thus only $Z_1$ contributes. This also explains the independence from the choice of the Abel base point.

On $C^3$ one can instead test $z$ against the alternating tensor of $a,b,\eta$ in the three slots. Restriction to the small diagonal gives six times the same product. If a slot is constant, either $\eta$ pulls back to zero or one obtains a scalar times the pairing of $\eta$ with $a$ or $b$. Thus these other terms vanish. We may project to the three middle factors throughout. In both calculations $\theta_u\Omega(\eta)=0$ for $u\in W$.

\section{Why the determinant survives}\label{sec3}

Take $g\ge4$, so $m\ge2$. It suffices to treat $r=m$. Use the tensor product of the $m$ coefficient spaces, and the alternating sum
\[
       L=\Omega(\eta_1)\wedge\cdots\wedge\Omega(\eta_m),
           \qquad (\eta_1,\ldots,\eta_m)\ \text{a basis of }E^* .
\]
The exterior sign here alternates the tensor slots in the underlying vector spaces. Let $w$ be a generator of $\bigwedge^m W$. Our test is $w\otimes L$. Work over a sufficiently small affine open so that relative cohomology commutes with the restrictions in use. Products of the homologically trivial classes belong to Leray step $m$. Their column $m$ is the exterior product of the first columns, since the filtration by base differentials is multiplicative. It evaluates to a nonzero multiple of the determinant of $\partial^{-1}$. The sign from the odd fibre degrees is common after the base forms are placed first. Thus the coefficient tensor alternates and the determinant terms add.

For precision we check both quotients involved in this assertion. For cycles of codimension $c$ in a smooth family the complex in column $l$ has spaces
$\Omega^l\otimes H^{c-l,c}$ at the indicated row and differential induced by Kodaira--Spencer. We use the dual, pairing by integration. A dual boundary map removes a tangent vector with alternating sign and applies its Higgs field to the coefficient. Since all $\Omega(\eta)$ are killed along $W$, $w\otimes L$ kills ordinary boundaries. By \cite[Propositions 1.3--1.4 and Lemma 1.5]{V}, for a class algebraically trivial on general fibres one must also kill a base one-form wedged with a closed coefficient in the preceding column of the shifted complex. Equivalently each
\[
                       (\iota_\alpha w)\otimes L,\qquad \alpha\in W^* ,
\]
must be a dual boundary. Indeed the dual coefficient has bidegree $(N-c+m,N-c)$ for fibre dimension $N$. Before removing a tangent vector we will use bidegree $(N-c+m+1,N-c-1)$, so the Higgs field has the required target. Transposing exterior multiplication by a base one-form gives contraction with its restriction to $W$. All such restrictions occur. The maps between the Hodge bundles may be taken of constant rank on a smaller open, so an identity in the fibre dual at a general point tests the indicated quotient.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small]
\node[draw=deep,rounded corners] (a) at (0,1.6) {$E\otimes\bigwedge^{m-1} E^*$};
\node[draw=deep,rounded corners] (b) at (7,1.6) {$W^*\otimes\bigwedge^m E^*$};
\node (c) at (0,0) {$v\otimes R$};
\node (d) at (7,0) {$[u\mapsto(\theta_u v)\wedge R]$};
\draw[->,sea,very thick] (a)--node[above] {onto} (b);
\draw[->,deep] (c)--(d);
\end{tikzpicture}
\caption{Only one slot is changed to a holomorphic triple. The transpose of this map, after removing the determinant line, is the restricted period differential.}
\end{figure}

Replace one entry of $L$ by $a\wedge b\wedge v$, $v\in A$, and alternate it with $m-1$ entries from $E^*$. For $u\in W$ the only differentiated entry is the new one. It becomes $\Omega(\theta_u v)$. Hence the required boundary map, with $w$ factored out, contains
\[
 E\otimes\bigwedge^{m-1}E^*
       \longrightarrow W^*\otimes\bigwedge^m E^*,\qquad
       v\otimes R\longmapsto [u\mapsto(\theta_u v)\wedge R].
\]
After cancelling the determinant line its image consists of all matrix coefficients of $W\to\Hom(E,E^*)$. These span $W^*$ by injectivity. All contracted tests are therefore boundaries. This is where the use of the full determinant, instead of a single ordered product of tests, matters.

All calculations hold at a general point of the original moduli base. No integrability of the subspace $W$ as a distribution is required. A putative algebraic equivalence at the geometric generic point spreads over a generically finite change of an open, where the infinitesimal test pulls back at an \'etale point. The contradiction and countability of the parameter spaces for equivalences give the very general statement. Vanishing of a lower power would imply vanishing of the top one. Multiplication projectors on each Jacobian send the Ceresa difference to $2Z_1$. Finally, a bounding chain in one factor times a second homologically trivial cycle pairs to zero with every K\"unneth representative. This proves the Abel--Jacobi assertion.

\section{A sharp genus bound for the primitive component}\label{sec4}

For a curve put $H=H^1(C,\Q)$. In $H^{\otimes 3r}$ take the traceless part, the intersection of the kernels of all pair contractions. On this part take type $\lambda=(r,r,1^r)$ for ordinary permutations of vector spaces. Because each factor is odd, the corresponding geometric permutation type is $\lambda'=(r+2,2^{r-1})$.

\begin{thm}\label{prim}
The component of $z^{\boxtimes r}$ of this primitive type is nonzero modulo algebraic equivalence on the very general curve precisely for $g\ge r+2$.
\end{thm}
\begin{proof}
We explain the correspondence used to specify the component. Use the middle projector of the curve and the rational central symmetric-group idempotent. In the tensor space project off the sum of the images of all insertions of the inverse pairing. This projection is a rational combination of pairing diagrams. Indeed choose a symplectic basis and take the sum of the composites of each contraction with its transpose for the ordinary positive definite coordinate metric. The transpose is insertion, up to a uniform sign convention. The sum is symmetric positive semidefinite with kernel the traceless part. Polynomial interpolation at zero and the other roots of the minimal polynomial gives a rational projection. The construction commutes with all permutations. All diagrams lift to relative correspondences using the diagonal and the point. If an idempotent in Chow is desired, apply the polynomial $x\mapsto 3x^2-2x^3$ repeatedly to the lift. Its idempotence error is divisible by the square of the preceding error. Kimura nilpotence applies to tensor powers of the motive of a curve \cite{K}. Thus after finitely many steps one obtains an idempotent. The argument with infinitesimal invariants uses only the action in realization. One may apply the polynomials to the relative diagrams before restricting to fibres.

Consider any $r$ of the $m$ triples of the full test. Its expansion is a sum of tensors which in these slots have the form
\[
       (a\wedge b\wedge\eta_{i_1})\wedge\cdots\wedge
                   (a\wedge b\wedge\eta_{i_r}).
\]
They are traceless since all the letters together are isotropic. They are of type $\lambda$. Indeed order the independent letters $a,b,\eta_{i_1},\ldots,\eta_{i_r}$ first in a basis. Replacing any letter by an earlier one gives zero by alternation within a triple or between triples. This is a highest weight vector of weight $\lambda$. Schur--Weyl duality gives the assertion. Hence the transposed correspondence in those slots fixes the full test. Applying the correspondence to the first $r$ cycles and leaving all others in place still gives a nonzero pairing. Here relative correspondences act on the graded term by their fibre action, by the filtered pullback, product and integration formulas. Nonvanishing for those $r$ slots follows. For $m=r=1$ the modified diagonal is symmetric in the geometric slots, and every contraction vanishes modulo algebraic equivalence as shown in Section~\ref{sec5}. The primitive projector therefore fixes it, so the genus-three argument in Section~\ref{sec1} applies. For $g<r+2$ the traceless tensor construction is zero: the first column would alternate more than $g$ letters, and contraction is injective on that exterior degree by symplectic Lefschetz. A homologically zero Chow idempotent here is zero by nilpotence.
\end{proof}

Since the symmetric-group idempotent alone must already give a nonzero class, the orbit contains its irreducible rational representation. The hook lengths in the first row of $\lambda'$ multiply to $(2r+1)(2r)r!$, and those in the remaining rows to $r!(r-1)!$. This proves the dimension bound. For $r=4$, genus six suffices, with 1925 independent classes. The genus bound concerns this constituent. It does not assert that all other constituents vanish below it.

\section{A rational fivefold and the upper limit for one class}\label{sec5}

\begin{thm}\label{rational}
For each $g\ge3$ there is a smooth projective rational fivefold $F$ and a cubic divisor polynomial $z_F$ in $\Griff^3(F)$ with $z_F^{\boxtimes r}\ne0$ for $1\le r\le g-2$. For each such $r$,
$\dim_\Q\Griff^{3r}(F^r)\ge f^{(r+2,2^{r-1})}$.
\end{thm}
\begin{proof}
One can fix the fivefold before taking any of the indicated powers. Take $W=C^3$ and a birational hypersurface model in $\PP^4$. Resolve the hypersurface by embedded resolution, then resolve the rational map of its smooth transform to $W$ by blowing up smooth centres. Perform each of these blowups on the ambient fourfold as well. This gives a smooth divisor $W'$ in a smooth rational fourfold with a birational morphism $W'\to W$. Write the finitely many divisors needed for the pullback of $z$ as differences of smooth very ample divisors. Blow up their successive copies in the ambient space. The strict transform of $W'$ is unchanged since these centres are Cartier on it, and the exceptional divisors restrict to the prescribed divisors. Thus on the resulting ambient fourfold $A$ a quadratic divisor polynomial restricts to the pullback of $z$.

Blow up $A\times\PP^1$ along $W'\times\{0\}$, with exceptional inclusion $j$ and ruling $p$. The image of the restricted polynomial under $j_*p^*$ is a cubic divisor polynomial $z_F$ on a rational fivefold $F$. A left inverse is $-p_*j^*$ followed by pushforward to $W$. This proves nonvanishing on $F^r$ for every $r\le g-2$, using a single $F$ and a single cycle. Permuting the individual curve slots before applying the split correspondences gives the same dimension bound. In fact, after the permutation each triple of slots is a copy of $W$. Apply the tensor power of the map from $W$ to $F$ just constructed, whose left inverse acts on every factor. Thus independence survives for the entire orbit.
\end{proof}

There is an unconditional upper limit for this construction. Modulo algebraic equivalence the class $z$ lies in the middle triple and is killed by each contraction. Indeed contraction of the small diagonal gives the tangent class on the remaining curve, and the middle projection kills its degree part. All degree-zero divisors vanish in the chosen equivalence. Its odd primitive third exterior summand has rank
\[
                   2h=\binom{2g}3-2g.
\]
The self-pairing of the class is zero by codimension. At $h+1$ slots the sum of all complete pairing diagrams on the input and output positions, using geometric crossings, has zero realization by the symplectic Pfaffian identity. The diagrams with a contraction on the input kill the cycle. The permutations contribute $(h+1)!$ times the cycle. Nilpotence of this homologically trivial endomorphism on a summand of a power of a curve therefore forces $z^{\boxtimes(h+1)}=0$ modulo algebraic equivalence. The same holds after the indicated pushforwards. In particular the addition calculation and the projector onto index one give $Z_1^{\boxtimes(h+1)}=0$ modulo algebraic equivalence.

\subsection*{A question} A fixed homologically trivial cycle whose every external power survived would contradict Voevodsky's smash-nilpotence conjecture \cite{Voe}. For a very general curve of genus $g$, what is the largest $r$ for which $z^{\boxtimes r}$ survives modulo algebraic equivalence?

\section*{Acknowledgment}
AI assistance contributed to the mathematical analysis, drafting and revision of this paper.

\end{document}